\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=25mm,top=24mm,bottom=25mm,footskip=12mm]{geometry}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Sharp Coefficients in a Height Inequality for Binary Cubic Forms},
 pdfauthor={Kika Zen-U Hotta},pdfsubject={A four-parameter height inequality over number fields and its applications},
 pdfkeywords={height inequalities, binary cubic forms, discriminants, abc inequality, Thue-Mahler equations}}
\ifdefined\pdfgentounicode
 \input{glyphtounicode}\pdfgentounicode=1
 \pdfglyphtounicode{parenleftbig}{0028}
 \pdfglyphtounicode{parenrightbig}{0029}
 \pdfglyphtounicode{parenleftBigg}{0028}
 \pdfglyphtounicode{parenrightBigg}{0029}
 \pdfglyphtounicode{summationdisplay}{2211}
 \pdfglyphtounicode{summationtext}{2211}
 \pdfglyphtounicode{productdisplay}{220F}
 \pdfglyphtounicode{producttext}{220F}
 \pdfglyphtounicode{radicalbig}{221A}
 \pdfglyphtounicode{braceleftbigg}{007B}
 \pdfglyphtounicode{bracerightbigg}{007D}
 \pdfglyphtounicode{braceleftBigg}{007B}
 \pdfglyphtounicode{bracerightBigg}{007D}
 \pdfglyphtounicode{tildewide}{02DC}
 \pdfglyphtounicode{mapsto}{007C}
\fi
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\cM}{\mathcal M}
\newcommand{\cH}{\mathcal H}
\newcommand{\cG}{\mathcal G}
\newcommand{\eps}{\varepsilon}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\Nm}{\mathrm N}
\newcommand{\ind}{\mathbf 1}
\newcommand{\lead}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\preprint}[2]{\href{#1}{#2}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\fn}{\varphi}
\newcommand{\vt}{\widetilde v}
\begin{document}
\begin{center}
 {\LARGE\bfseries Sharp Coefficients in a Height Inequality\\[4pt]
 for Binary Cubic Forms\par}
 \vspace{5pt}
 {\large Kika Zen-U Hotta\par}
 \vspace{3pt}
 {\small\textit{Date:} December 20, 2026\par}
 \vspace{2pt}
 {\small\href{https://www.researchgate.net/publication/419619303_Sharp_Coefficients_in_a_Height_Inequality_for_Binary_Cubic_Forms}{ResearchGate posting} at
 \href{https://api.datacite.org/dois/10.13140/RG.2.2.13307.96809}{13:53:54~UTC}\qquad
 \href{https://doi.org/10.13140/RG.2.2.13307.96809}{DOI \texttt{10.13140/RG.2.2.13307.96809}}\par}
\end{center}
\begingroup\small
\noindent\textbf{Abstract.}
We determine the exact range of the four coefficients in the height inequality
\[
 (1-\eta)h(P)\le\lambda\delta_K+\nu N+\alpha h(F)+\beta S_1+O(1)
\]
for binary cubic forms \(F\) of nonzero discriminant \(D\) and points \(P\) with \(F(P)\ne0\).
Here \(h\) denotes absolute logarithmic height and \(\delta_K\) the logarithmic root discriminant of \(K\).
In locally primitive coordinates, \(N\) counts primes dividing \(F(P)\) and \(S_1\) counts primes away from \(6F(P)\) that divide \(D\) exactly once.
Both counts use normalized logarithmic weights.
Fix \(d_0\ge2\). Over number fields \(K\) of degree at most \(d_0\), the inequality holds uniformly for every \(0<\eta<1\) if and only if
\(\lambda,\nu,\alpha\ge1\) and \(\alpha+4\beta\ge3\).
Thus including \(S_1/2\) lowers the optimal coefficient of \(h(F)\) from \(3\) to \(1\).
Let \(R\) count primes away from \(6F(P)\) with multiplicity \(\max\{v(D)-3,0\}\) and the same weights.
For \(\nu=1\) and admissible coefficients, we can subtract \(\kappa R\) exactly when \(12\kappa<3\alpha+1\).
For any fixed integer \(q\ge1\), both conditions on \(\alpha\) and \(\beta\) remain sharp for primitive integral solutions of \(F(x,y)=q^3\), even for irreducible cubics with Galois group \(S_3\) and a prescribed number of real roots.
\par\endgroup

\section{The height inequality}\label{s:main}

Fix an integer \(d_0\ge1\) and a number field \(K\) of degree \(\ell\le d_0\).
Let \(F\in K[X,Y]\) be a binary cubic with \(D=\disc F\ne0\), and take
\(P=(x:y)\in\PP^1(K)\) with \(F(P)\ne0\). We use the maximum norm for the absolute logarithmic heights of \(P\) and the coefficient vector of \(F\).
At each finite place \(v\), we scale the two vectors separately so that each is integral and has a unit entry. We write
\[
 e_v=v(D),\quad f_v=v(F(P)),\quad v(K^\times)=\Z,\quad
 \omega_v=\ell^{-1}\log\Nm v,\quad \delta_K=\ell^{-1}\log|\disc K|.
\]
Here \(\Nm v\) is the residue field size. The remaining freedom to scale by units leaves \(e_v,f_v\) unchanged. With \([u]_+=\max(u,0)\), put
\[
 N=\sum_{f_v>0}\omega_v,\qquad
 S_1=\sum_{\substack{v\nmid6,\ f_v=0\\ e_v=1}}\omega_v,\qquad
 R=\sum_{\substack{v\nmid6\\ f_v=0}}[e_v-3]_+\omega_v .
\]
\begin{thm}\label{t:main}
For \(0<\eta<1\) and \(0\le\kappa<1/3\), there is an explicit \(C=C(d_0,\eta,\kappa)\) such that
\begin{equation}\label{eq:main}
 (1-\eta)h(P)\le\delta_K+N+h(F)+\tfrac12 S_1-\kappa R+C.
\end{equation}
For any fixed such \(\kappa\) and real \(\lambda,\nu,\alpha,\beta\), the inequality
\begin{equation}\label{eq:region}
 (1-\eta)h(P)\le\lambda\delta_K+\nu N+\alpha h(F)+\beta S_1-\kappa R+O(1)
\end{equation}
holds for every \(0<\eta<1\), uniformly in \(K,F,P\), if and only if
\begin{equation}\label{eq:cone}
 \lambda\ge1,\qquad \nu\ge1,\qquad \alpha\ge1,\qquad \alpha+4\beta\ge3 .
\end{equation}
For \(d_0=1\), we omit the condition on \(\lambda\) since \(\delta_{\Q}=0\).
The implicit constant may depend on \(d_0,\eta\) and the fixed coefficients.
\end{thm}

We prove \eqref{eq:main} in Section~\ref{s:proof}. Sections~\ref{s:integers} and~\ref{s:families} establish sharpness, including failure at \(\kappa=1/3\).
\newpage
\section{How the discriminant affects the bound}\label{s:integers}\label{s:sharp}

OpenAI's moving-form theorem \cite[Theorem B]{OAI} puts \(h(F)\) and
\(\delta_K\) in one error term. Le \cite[Theorem 1.4(b), \S2]{Le} obtains
the exponent \(3+\eps\) for a fixed nonzero value over \(\Q\) and treats
primes of discriminant order one separately. In \eqref{eq:main} such a prime
contributes half its weight if \(v\nmid6\) and \(f_v=0\). A prime of order at least four can
reduce the bound. The next result determines how much one can subtract.

\begin{thm}\label{t:end}
Fix \(\nu=1\) and allow any real \(\kappa\). Then \eqref{eq:region} holds
with the quantifiers of Theorem~\ref{t:main} if and only if
\eqref{eq:cone} holds and
\[
                         12\kappa<3\alpha+1 .
\]
\end{thm}
At \(\alpha=1\) and \(\beta=1/2\), the endpoint is \(1/3\). In Section~\ref{s:families} we show that equality fails even for \(F(x,y)=1\) and Galois group \(S_3\), whether we require one real root or three.

\lead{The inequality over \(\Q\)}
Let \(F=aX^3+bX^2Y+cXY^2+dY^3\) be a primitive integral cubic.
For coprime integers \(x,y\) put \(m=F(x,y)\ne0\),
\(B=\max(|a|,|b|,|c|,|d|)\) and \(M=\max(|x|,|y|)\). Set
\[
 Q=\prod_{\substack{p\nmid6m\\v_p(D)=1}}p,\qquad
 \Pi=\prod_{p\nmid6m}p^{[v_p(D)-3]_+},\qquad
 \rad(n)=\prod_{p\mid n}p\quad(n\ge1).
\]
Thus \(S_1=\log Q,\ R=\log\Pi,\ N=\log\rad(|m|)\). Equation~\eqref{eq:main} reads
\begin{equation}\label{eq:int}
 M^{1-\eta}\ll_{\eta,\kappa} B\,\rad(|m|)\sqrt Q\,\Pi^{-\kappa}.
\end{equation}
For example, \(F=X^3+p^{2j}XY^2\), \(p>3\) prime, \(j\ge1\), gives
\(m=1\) at \((1,0)\), \(D=-4p^{6j}\), \(Q=1\), and \(\Pi=p^{6j-3}\).
Here \(B=p^{2j}\), so \(R/h(F)=3-3/(2j)\). Even when \(Q=1\), the term \(-\kappa R\) can remove almost all of \(h(F)\) if we choose \(\kappa\) close to \(1/3\) and then take \(j\) large.

\lead{Sufficiency in both theorems}
We first explain how \eqref{eq:main} implies the full range of upper bounds. The identity
\[
 D=b^2c^2-4ac^3-4b^3d-27a^2d^2+18abcd
\]
gives \(|D|\le54\|F\|^4\) at infinity. For arbitrary global representatives,
\(\log|D|_v=4\log\|F\|_v-e_v\log\Nm v\) at finite places. By the product formula,
\begin{equation}\label{eq:D}
 S_1+R\le\mathcal D:=\sum_{v\ {\rm finite}}e_v\omega_v\le4h(F)+\log54 .
\end{equation}
We can therefore use any increase in \(\alpha\) to lower \(\beta\) or raise \(\kappa\), or both.
Choose \(k=\max\{0,\kappa-(\alpha-1)/4\}<1/3\) and apply \eqref{eq:main}
with \(k\). Since \(1/2-\beta\le(\alpha-1)/4\), we have
\[
 (1/2-\beta)S_1+(\kappa-k)R\le(\alpha-1)(h(F)+\tfrac14\log54).
\]
This proves both sufficiency assertions with additive constant
\(C(d_0,\eta,k)+(\alpha-1)(\log54)/4\).

\lead{The optimal coefficient of \(h(F)\)}
For \(\lambda,\nu\ge1\) and \(0\le\kappa<1/3\) we have
\(\alpha_{\min}=\max(1,3-4\beta)\). The table gives the range of \(\kappa\) at this minimum when \(\nu=1\). By Theorem~\ref{c:restricted}, each threshold remains sharp for a fixed cube with group \(S_3\) and prescribed signature.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
\(\beta\) & \(\alpha_{\min}\) & Admissible \(\kappa\) at \(\alpha_{\min}\) & Form and discriminant terms\\
\midrule
\(0\) & \(3\) & \(\kappa<5/6\) & \(3h(F)-\kappa R\)\\
\(1/4\) & \(2\) & \(\kappa<7/12\) & \(2h(F)+S_1/4-\kappa R\)\\
\(1/2\) & \(1\) & \(\kappa<1/3\) & \(h(F)+S_1/2-\kappa R\)\\
\bottomrule
\end{tabular}
\end{center}
\newpage
\lead{The field and the value}
For \(F=XY(X-Y)\) we have \(S_1=R=h(F)=0\).
We let \(h(P)\) tend to infinity while keeping either \(\delta_K\) or \(N\) bounded. The coefficient of the other term must then be positive, so we can use an upper bound for that term.

For \(P=(2^j:1)\) over \(\Q\), \(h(P)=j\log2\) and
\(N=\log\rad(2(2^j-1))\le(j+1)\log2\). This is the sharpness example
of \cite[\S1]{OAI}. Letting \(j\to\infty\) and then \(\eta\downarrow0\)
gives \(\nu\ge1\).

For \(d_0\ge2\) set \(t=2^j,\ j\ge1\). Let \(z\) solve
\(z^2-(t^2+2)z+1=0\) and put \(P=(z:1)\).
Since \(t^2<t^2+4<(t+1)^2\), the field \(K=\Q(\sqrt{t^2+4})\) is quadratic. The norms of \(z,1-z\)
are \(1,-t^2\), so \(N\le\log2\). The two conjugates are reciprocal,
giving \(h(P)=\log t+O(1)\). Since \(|\disc K|\) divides \(4(t^2+4)\),
\(\delta_K\le\log t+O(1)\). This forces \(\lambda\ge1\).

\lead{The form and the primes of order one}
Section~\ref{s:families} constructs primitive irreducible examples at \(m=1\).
The first sequence has \(M\asymp B^3,\ Q=B^{4+o(1)}\) and \(R=o(\log B)\).
The second has fixed discriminant, \(M\to\infty\) and \(B\ll M\).
They give \(\alpha+4\beta\ge3\) and \(\alpha\ge1\), respectively, for
every fixed real \(\kappa\). Their proofs use only the upper bound
\eqref{eq:int} with \(\kappa=0\).

\lead{An obstruction for every \(\nu\ge1\)}
We use a change of variables to turn the second integer example of \cite[\S1]{OAI} into a family with large discriminant order at \(7\). Put \(A=3^{2^j}\) for \(j\ge1\). Then
\(2^{j+2}\mid A-1\) by repeated squaring, so
\[
 \rad(A(A-1))\le3(A-1)/2^{j+1}.
\]
Take the greatest power \(T=7^k\le A^2\), put
\(v=\lceil T/A\rceil,\ u=Av-T\), and define
\[
 F(X,Y)=(AX+uY)(X+vY)((A-1)X+(u-v)Y),\qquad P=(1:0).
\]
The substitution has determinant \(T\). Hence \(D=T^6\) and \(m=A(A-1)\).
Since \(3\) has order \(6\) modulo \(7\), we have \(7\nmid m\).
This gives primitivity at \(7\), and at every other prime the substitution
is invertible. Since \(A^2/7<T\le A^2\) and \(0\le u<A\), all matrix entries are \(O(A)\). Thus
\[
 h(F)\le3\log A+O(1),\qquad S_1=0,\qquad R=12\log A+O(1).
\]
At \(12\kappa=3\alpha+\nu\), the coefficients of \(\log A\) in these bounds cancel. Since \(\alpha\ge1\), the right side of \eqref{eq:region} is then at most \(-\nu(j+1)\log2+O(1)\), whereas \(h(P)=0\). Increasing \(\kappa\) only
decreases the bound. This proves the strict condition in Theorem~\ref{t:end}.

The failure persists with unbounded point height. Substitute
\((X,Y)\mapsto(Y,X-jY)\) and use \(P=(j:1)\). This preserves the
discriminant and value and adds at most \(O(\log j)\) to \(h(F)\).

\begin{cor}\label{c:five}
Assume \(0\le\beta\le\alpha/2\) and put \(s=\min\{\nu,(\alpha+4\beta)/3\}\).
Suppose \(\lambda\ge s\) if \(d_0\ge2\). Then for arbitrary real \(\kappa\)
the exact conditions for \eqref{eq:region} are \eqref{eq:cone} and
\[
 \kappa<\min\left\{\frac{3\alpha+\nu}{12},\frac{5\alpha+2\beta}{18}\right\}.
\]
\end{cor}
\begin{proof}
The first strict bound was just proved. The second follows from
Theorem~\ref{c:restricted} at \(m=1\). Conversely \(1\le s\le\alpha\)
under \eqref{eq:cone}. We multiply \eqref{eq:main} at \(0\le k<1/3\) by \(s\) and use \(h(P)\ge0\). Since \(s/2-\beta\le(\alpha-s)/4\),
\eqref{eq:D} permits the subtraction of \((sk+(\alpha-s)/4)R\) in
\eqref{eq:region}. The supremum of \(sk+(\alpha-s)/4\) is \((3\alpha+s)/12\), the stated minimum. For each smaller \(\kappa\) we choose one \(k<1/3\) sufficiently close to \(1/3\).
\end{proof}

For example, if \(\alpha=2,\ \beta=1/2,\ \lambda\ge\nu\ge1\),
then the supremum is \((6+\nu)/12\) up to \(\nu=4/3\) and stays
at \(11/18\) thereafter. The first threshold comes from varying \(m\). The second already occurs at \(m=1\).
\newpage
\section{Proof of the height bound}\label{s:proof}

We apply \(abc\) over \(K\) to three quantities built from the cubic. A local sum \(J\) enters the height bound with a minus sign and the prime count with a plus sign. Their cancellation leaves a saving at discriminant orders above \(3\).

\lead{Arithmetic input}
Put \(T_0(t)=t,\ T_{i+1}(t)=2^{T_i(t)}\). For \(0<\tau\le1/2\) set
\[
 A(d_0,\tau)=T_2\bigl(((d_0+3)!)^{160}\lceil1/\tau\rceil^2\bigr).
\]
For \(z\in K\setminus\{0,1\}\), let \(N_K(z)\) be the sum of \(\omega_v\) over
finite \(v\) with \(v(z)\ne0\) or \(v(1-z)\ne0\). We use
\begin{equation}\label{eq:abc}
 (1-\tau)h(z)\le\delta_K+N_K(z)+A(d_0,\tau),
 \qquad h(z)=h(z:1).
\end{equation}
In the fixed-degree theorem of Alpöge, Anonymous, and Claude
\cite[project 13]{AAC}, take \(n=\lceil1/\tau\rceil-2\). Multiply by
\((n+1)/(n+2)\ge1-\tau\) and bound \(\ell\) by \(d_0\) in the constant.
See also \cite{Sernau}. We take
\(\theta=\min(\eta/2,1-3\kappa)>0\). We obtain \(C=A(d_0,\theta/6)+8\).

\lead{The auxiliary equation}
Using the coefficient notation of Section~\ref{s:integers} over \(K\), define
\[
 \cH=(b^2-3ac)X^2+(bc-9ad)XY+(c^2-3bd)Y^2,\quad
 \cG=F_X\cH_Y-F_Y\cH_X .
\]
The Hessian \(\cH\) and Jacobian \(\cG\) satisfy the classical identity
\begin{equation}\label{eq:cayley}
 U=V+W,\qquad U=4\cH(P)^3,\quad V=\cG(P)^2,\quad W=27D F(P)^2.
\end{equation}
The cube in \(U\) and the square in \(V\) account for the fractions \(1/3\)
and \(1/2\) in the prime count below. Each entry is homogeneous of degree \(6\) in \(F\) and of degree \(6\) in \(P\).
Write \(T=h(U:V:W)\). In local primitive coordinates let
\[
 r_v=\min\{v(U),v(V),v(W)\},\quad
 J_v=\frac{e_v}{2}-\frac{r_v}{6},\quad J=\sum_{v\ {\rm finite}}J_v\omega_v,
\]
with \(v(0)=+\infty\). The subtraction of \(r_v\) removes the common factor.

\begin{lem}\label{l:height}
At every finite place \(r_v\le3e_v+3v(6)\). Globally,
\begin{equation}\label{eq:ht}
 h(P)\le h(F)+T/6-J+\log32.
\end{equation}
\end{lem}
\begin{proof}
We use the discriminant identity
\begin{equation}\label{eq:decomp}
 D=(b^2-3ac)(c^2-4bd)+a(-c^3+6bcd-27ad^2).
\end{equation}
A substitution of determinant \(1\) preserves \(D\) and acts on \(\cH\)
by substitution, since \(\cH=-\tfrac14\det(\partial_i\partial_j F)\).
At \(v\), complete the primitive column \((x,y)^t\) to a matrix in
\(\mathrm{SL}_2(\mathcal O_v)\). In the new form, \(a\) and \(b^2-3ac\) become
\(F(P)\) and \(\cH(P)\). If \(r_v>3e_v+3v(6)\), the orders of \(W\) and \(U\)
give \(f_v>e_v\) and \(v(\cH(P))>e_v\). Both terms in \eqref{eq:decomp} would then have order greater than \(e_v\).

At an archimedean place, write \(B,M\) for the local maximum norms
of \(F,P\). Take a matrix of determinant \(1\) whose first column is
\((x/M,y/M)^t\). For its second column use a coordinate vector times a
scalar of modulus \(1\), choosing the coordinate opposite a largest entry.
The transformed coefficients have modulus at most \(6B\). By \eqref{eq:decomp},
\[
 |D|\le 180B^2|\cH(P)|/M^2+7\,344B^3|F(P)|/M^3.
\]
Here \(180=5\cdot6^2\) and \(7\,344=34\cdot6^3\).
One summand is at least \(|D|/2\). Using \(U\) or \(W\) gives
\(\|(U,V,W)\|^{1/6}\ge M\sqrt{|D|}/(32B)\).
\newpage
To sum these estimates, take global representatives and form the local ratio
\[
 \frac{\|(U,V,W)\|_v\,\|F\|_v^6}{\|P\|_v^6 |D|_v^3}.
\]
It is unchanged by either scaling. At a finite place with
\(|a|_v=(\Nm v)^{-v(a)}\), its logarithm is \(6J_v\log\Nm v\).
At infinity its logarithm is at least \(-6\log32\).
Sum with archimedean multiplicities \(1,2\) and divide by \(\ell\).
The product formula for \(D\) yields
\(T+6h(F)-6h(P)\ge6J-6\log32\), proving \eqref{eq:ht}.
\end{proof}

\begin{lem}\label{l:support}
If \(UV\ne0\), then
\begin{equation}\label{eq:support}
 N_K(U/W)\le\tfrac56 T+N+\tfrac12 S_1+J-R/3+\tfrac32\log6 .
\end{equation}
\end{lem}
\begin{proof}
At \(v\) subtract \(r=r_v\) from \(v(U),v(V),v(W)\) to obtain \(i,j,k\).
By \eqref{eq:cayley} at most one is positive. Since \(1-U/W=-V/W\), the indicator that \(v\) contributes to \(N_K(U/W)\) is \(I=\ind_{i+j+k>0}\). With \(e=e_v,\ f=f_v\), we claim
\begin{equation}\label{eq:loc}
 I-i/3-j/2\le J_v+\ind_{f>0}
       +\tfrac12\ind_{v\nmid6,\,e=1,\,f=0}-\tfrac13 R_v+\tfrac32v(6),
\end{equation}
where \(R_v\) denotes the coefficient of \(\omega_v\) in \(R\).
For \(v\mid6\) or \(f>0\), use \(I\le1\) and \(J_v\ge-v(6)/2\) from
Lemma~\ref{l:height}. Otherwise \(r\le v(W)=e\). The remaining cases explain
exactly where \(S_1\) enters.
\begin{center}
\begin{tabular}{@{}l@{\quad}p{0.848\linewidth}@{}}
\toprule
Order & Verification of \eqref{eq:loc} for \(v\nmid6\) and \(f=0\)\\
\midrule
\(e=0\) & \(r=k=0\). A positive \(i\) is at least \(3\) and a positive \(j\) at least \(2\).\\[3pt]
\(e=1\) & \(r=1\) would force both \(i,j>0\). Hence \(r=0,\ k=1\) and \(i=j=0\).
The extra \(1/2\) supplies the difference between \(I=1\) and \(J_v=1/2\).\\[3pt]
\(e=2\) & If \(r=0\), then \(J_v=1\). Otherwise \(i\ge3-r\ge1\), so the left
side is at most \(2/3\le J_v\).\\[3pt]
\(e\ge3\) & \(J_v\ge e/3=1+R_v/3\).\\
\bottomrule
\end{tabular}
\end{center}
By the product formula applied to \(U\), \(\sum i_v\omega_v\le T\). Indeed,
the sum is the finite part of the height of \((1:V/U:W/U)\).
Similarly \(\sum j_v\omega_v\le T\). The two sums contribute at most \((1/3+1/2)T=5T/6\), giving \eqref{eq:support}.
\end{proof}

\begin{proof}[Proof of \eqref{eq:main}]
If \(UV\ne0\), then \(U/W\ne0,1\) and \(T\le h(U/W)+\log2\) since \(V=U-W\). We apply \eqref{eq:abc} with \(\tau=\theta/6\)
and subtract \(5T/6\) using \eqref{eq:support} to get
\[
 \frac{1-\theta}{6}T
 \le\delta_K+N+\tfrac12 S_1+J-R/3+
 A(d_0,\theta/6)+\log2+\tfrac32\log6 .
\]
This also holds for \(UV=0\). Then \(T=0\) and \(J-R/3\ge-\tfrac12\log6\), since \(r_v\le e_v\) on the support of \(R\).
Multiply \eqref{eq:ht} by \(1-\theta\) and substitute the last bound.
The terms involving \(J\) combine to \(J-(1-\theta)J=\theta J\).
Since \(J\le\tfrac12\mathcal D\le 2h(F)+\tfrac12\log54\) by \eqref{eq:D}, we get
\[
 (1-\theta)h(P)\le\delta_K+N+\tfrac12 S_1+
 (1+\theta)h(F)-R/3+A(d_0,\theta/6)+8 .
\]
Here \(\log32+\log2+\tfrac32\log6+\tfrac14\log54<8\).
If \(h(P)<h(F)-\kappa R\), then \eqref{eq:main} is immediate. Otherwise,
\(\theta h(F)\le\theta h(P)+\theta\kappa R\).
Now \(2\theta\le\eta\) and \((1+\theta)\kappa\le1/3\), proving \eqref{eq:main}.
\end{proof}

\lead{An explicit constant over \(\Q\)}
Only integer \(abc\) is needed for \eqref{eq:int}. For \(UV\ne0\), divide the
entries of \eqref{eq:cayley} by their gcd and order their absolute values.
The largest is the sum of the other two and its logarithm is \(T\).
With \(n=\lceil6/\theta\rceil-2\), the rational bound in \cite[project 11]{AAC}
gives \((1-\theta/6)T\le N_\Q(U/W)+\log T_3(12n+90)\).
Repeating the last step without \(\log2\) gives the valid multiplier
\(32\cdot6^{3/2}\cdot54^{\theta/2}T_3(12n+90)\) in \eqref{eq:int}.
\newpage
\section{Sharpness at a fixed cube}\label{s:families}

\begin{thm}\label{c:restricted}
Fix an integer \(q\ge1\) and a sign \(\sigma=\pm1\). For primitive irreducible integral cubics \(F\) with group \(S_3\) and \(\sgn D=\sigma\), consider the bound for primitive solutions of \(F(x,y)=q^3\)
\[
 M^{1-\eta}\ll_{q,\eta,\alpha,\beta,\kappa} B^\alpha Q^\beta\Pi^{-\kappa}
 \qquad\text{for every }0<\eta<1 .
\]
For \(0\le\kappa<1/3\) and real \(\alpha,\beta\), this holds exactly when
\(\alpha\ge1,\ \alpha+4\beta\ge3\).
For \(0\le\beta\le\alpha/2\) and any real \(\kappa\), the exact conditions are
\[
 \alpha\ge1,\qquad \alpha+4\beta\ge3,\qquad 18\kappa<5\alpha+2\beta .
\]
\end{thm}
The first upper bound follows from \eqref{eq:main} and \eqref{eq:D}. We construct two families at \(m=1\), then pass to \(q^3\) without changing the growth rates of \(B\) and \(M\).

\lead{Forcing \(\alpha+4\beta\ge3\)}
We start with the identity
\begin{equation}\label{eq:family}
 F_{t,s}=X^3+tX^2Y-sXY^2+stY^3,\qquad
 F_{t,s}\big(t(t^2+s),s-t^2\big)=8s^2t^5 .
\end{equation}
The ratio of the arguments is the Newton iterate from \(-t\) for \(F_{t,s}(X,1)\) when defined. We choose units to cancel \(s^2t^5\) after rescaling. Let \(\fn=(1+\sqrt5)/2\), write a bar for
conjugation, and take \(n=5+96j\) if \(\sigma=1\), \(n=1+96j\) otherwise,
with \(j\ge0\). Put
\[
 t=\fn^n,\qquad s=-\sigma\fn^\sigma,\qquad
 u=\fn^{-(n+\sigma)/2},\qquad \rho=\fn^{-(3n+\sigma)/2},
\]
\[
 F(X,Y)=uF_{t,s}(X+\fn Y,X+\bar\fn Y),\qquad A=\rho\,t(t^2+s)/2.
\]
Since \(\bar t=-1/t,\ \bar s=-1/s,\ \bar u/u=st\), swapping the two arguments
after conjugation leaves \(F\) invariant. Its coefficients are therefore integers. Also \(\bar\rho/\rho=-st^3\), so
\(\bar A=\rho(s-t^2)/2\). Since \(\fn^3\equiv1\bmod2\) and \(2n\equiv\sigma\bmod3\), we have \(t^2\equiv s\bmod2\) in \(\Z[\fn]\). Thus \(A\) is integral. Write \(A=x+\fn y\) with \(x,y\in\Z\). Then
\[
 F(x,y)=u\rho^3s^2t^5=1,
\]
so both vectors are primitive. The fixed invertible linear substitution
on cubics gives \(B\asymp |ut|\asymp\fn^{n/2}\). Likewise
\(M\asymp\max(|A|,|\bar A|)\asymp\fn^{3n/2}\).

The discriminant equals \(125u^4\cdot4s(s^2-11st^2-t^4)=500(\Lambda-11)\),
where \(\Lambda=\sigma(\fn^{2n-\sigma}-\fn^{-(2n-\sigma)})\). It has sign
\(\sigma\). Since \(\fn^{48}\equiv1\bmod42\) by reduction modulo \(2,3,7\),
the coefficients stay congruent to their initial values.
\begin{center}
\begin{tabular}{@{}ccrrc@{}}
\toprule
\(\sigma\) & Coefficients at \(j=0\) & \(P\) & \(D\) & Irreducible modulo\\
\midrule
\( +1\) & \((-1,16,-2,-2)\) & \((3,7)\) & \(32\,500\) & \(3\)\\
\( -1\) & \((3,7,11,1)\) & \((0,1)\) & \(-7\,500\) & \(7\)\\
\bottomrule
\end{tabular}
\end{center}
Neither reduction has a projective root. The positive discriminant is always \(6\bmod7\), a nonsquare, and the negative one cannot be a square. Both groups are therefore \(S_3\). The two signs give three real roots and one real root, respectively.

\lead{The radical at the upper exponent}
For any sequence with \(B\to\infty\) and \(\rad(|m|)=B^{o(1)}\),
\begin{equation}\label{eq:near}
 M=B^{3+o(1)}\quad\Longrightarrow\quad Q=B^{4+o(1)},\qquad |D|/Q=B^{o(1)} .
\end{equation}
Indeed, \eqref{eq:int} at \(\kappa=0\) gives
\(\liminf\log Q/\log B\ge4-6\eta\) for every \(\eta>0\) small enough, and
\(Q\le|D|\le54B^4\). In particular \(R=o(\log B)\).
Applying the proposed inequality to the preceding family now gives
\(3(1-\eta)\le\alpha+4\beta\) even for negative \(\beta\).
Letting \(\eta\downarrow0\) gives the claim.
\newpage
\lead{Relation to Hall's problem}
For the preceding family put \(z=-\Lambda/2\). Direct substitution gives
\[
 \cH(P)=5(z^2+6z+4),\qquad
 \cG(P)^2=500(z^2+1)(z^2+9z+19)^2.
\]
Since \(k=2n-\sigma\) is an odd multiple of \(3\), writing
\(\fn^k=a+b\fn\) gives \(2\mid b\) and \(z^2+1=5(b/2)^2\) by the norm. In particular \(z\) is an integer.
Dividing \eqref{eq:cayley} by \(500\) gives the identity equivalent to
Danilov's example in \cite[p.~5, after (3)]{Dujella}.
Our use of the identity requires integral cubics of controlled size,
with value one and prescribed signature.

\lead{Forcing \(\alpha\ge1\)}
We now keep the discriminant fixed. Consider
\begin{equation}\label{eq:fixed}
 G_t=X^3+3tX^2Y-3\sigma XY^2-\sigma tY^3,\qquad
 \disc G_t=108\sigma(t^2+\sigma)^2 .
\end{equation}
Take \(F_0=G_3\). None of \(\pm1,\pm3\) is a root, so \(F_0\) is
irreducible. Its discriminant is \(3\sigma[6(9+\sigma)]^2\), giving
group \(S_3\). For the cyclic case in Section~\ref{s:apps} take instead
\(F_0=X^3-3XY^2-Y^3\), irreducible with \(D_0=81\).
Each starting form has \(Q=1\) and \(F_0(1,0)=1\).

Let \(p_i/d_i\) be the continued fraction convergents of a real root
\(\zeta\) of \(F_0(X,1)\), and let \(V_i\) have columns \((p_i,d_i)^t\)
and \((p_{i-1},d_{i-1})^t\). Put
\[
 F_i=F_0\circ V_i,\qquad P_i=V_i^{-1}(1,0)^t .
\]
Since \(\det V_i=\pm1\), we have \(F_i(P_i)=1,\ D_i=D_0,\ M_i=d_i\).
The transformed factor \(X-\zeta Y\) has coefficients bounded by
\(1/d_i\), since \(|p_i-\zeta d_i|<1/d_{i+1}\)
\cite[Propositions 7--8 and Theorem 10]{Booher}. The other factors have
coefficients \(O(d_i)\), so \(B_i\ll d_i\). Now \(Q=1\) and \(\Pi\) is fixed.
A negative \(\alpha\) is impossible. For \(\alpha\ge0\) we take \(i\to\infty\)
and then \(\eta\downarrow0\) to obtain \(\alpha\ge1\).

\lead{Passing to a prescribed cube}
To keep both vectors primitive, we need a direction distinct from \(P\) on which \(F\) is nonzero modulo each \(p\mid q\). In fact, at least two directions give nonzero values modulo every prime. For \(p\ge5\) a nonzero cubic has at
most three roots. For the two forms in the table, \(G_3\) with \(\sigma=1,-1\), and the cyclic form, in that order, the counts are \(2,2,2,2,3\) modulo \(2\)
and \(4,2,3,3,3\) modulo \(3\), by substitution. Unimodular substitution preserves these counts.
For every \(p\mid q\) choose one such direction distinct from that of \(P\).
Lift the directions to a primitive \(T=(a,b)^t\). Take \(b\) to be the
product of primes with direction \((1:0)\), and impose \(a\equiv1\)
there and \(a\equiv br\) at the other directions \((r:1)\).
Fix one lift per list and an integral \(W\) with \(\det(T,W)=1\).
For \(L=[T,qW]\) set
\[
 F'=F\circ L,\quad P'=\operatorname{adj}(L)P,\quad F'(P')=q^3,\quad D'=q^6D .
\]
Indeed \(LP'=qP\). At \(p\mid q\), the leading coefficient \(F(T)\) and the second entry
\(\det(T,P)\) are units. Elsewhere \(L\) is invertible locally.
Both vectors are primitive. The splitting field, irreducibility, sign and
discriminant square class are preserved. As \(q\) is fixed, the finite list of matrices gives
\(B'\asymp_q B,\ M'\asymp_q M\). Thus \eqref{eq:near} still applies in the
first family, and the second still has fixed discriminant with \(Q=1\).
We have now proved the two necessary conditions for every \(q\), completing the proofs of Theorems~\ref{t:main} and~\ref{t:end}.

\lead{The strict endpoint at a fixed cube}
For \(0\le\beta\le\alpha/2\) set \(r=(\alpha+4\beta)/3\). Under the first two
conditions, \(1\le r\le\alpha\). Raise \eqref{eq:int} with \(0\le k<1/3\)
in place of \(\kappa\) to the power \(r\), using \(M\ge1\). As
\(\rad(|m|)\) is fixed and \(Q\Pi\le54B^4\), the resulting bound is
\[
 M^{1-\eta}\ll B^\alpha Q^\beta\Pi^{-rk-(\alpha-r)/4}.
\]
Here \(r/2-\beta=(\alpha-r)/4\). Since \(rk+(\alpha-r)/4\) tends to \((5\alpha+2\beta)/18\) as \(k\uparrow1/3\), we can choose \(k\) for every \(\kappa\) below this limit.
\newpage
\lead{Failure at equality}
We first find a single prime \(p\nmid30q\) whose order in \(D\) becomes arbitrarily large in the first family. For a sufficiently large prime \(\ell_0>(30q)^2\), consider
\[
             1+\fn^4+\cdots+\fn^{4(\ell_0-1)} .
\]
Its absolute norm tends to infinity with \(\ell_0\), since the conjugate sum tends to \(1/(1-\fn^{-4})\). No prime ideal above \(30q\) divides
it, since the residue of \(\fn^4\) would have order \(\ell_0\) or the residue
characteristic would be \(\ell_0\). Fix a prime ideal divisor \(\mathfrak p\)
over \(p\). Since \(\fn^{4\ell_0}\equiv1\bmod\mathfrak p\), for each integer \(h\ge1\) we have \(\fn^{4\ell_0 p^{h-1}}\equiv1\bmod\mathfrak p^h\) by the binomial
theorem. Choose increasing \(j\) with \(2n-\sigma\equiv5\sigma\bmod 4\ell_0 p^{h-1}\).
This is possible since the step is \(192\), its gcd with the modulus is
\(4\), and the initial difference is \(4\) or \(8\). Thus
\(\Lambda\equiv\fn^5-\fn^{-5}=11\bmod\mathfrak p^h\).
Since only \(5\) ramifies in \(\Q(\sqrt5)\), \(p^h\mid D\), also after the lift to \(q^3\).

We next move the solution to \((1,0)\) and increase the order at \(p\). Write \(F,P,B,M\) for the lifted data. Let \(T\) be the largest power of
\(p\) at most \(M^2\). Complete \(P\) to an integral matrix \(U\) of
determinant \(T\) with entries \(O(M)\). Indeed, solve \(\det(P,W)=T\)
by primitivity, then add a multiple of \(P\) to make \(|W_i|\le M/2\) in a row \(i\) with \(|P_i|=M\). The other entry is at most \(3M/2\) in modulus.
The form \(F^*=F\circ U\) has value \(q^3\) at \((1,0)\). It is primitive
since \(p\nmid q\) and \(U\) is invertible away from \(p\). Its group and
signature are unchanged. From \(D^*=T^6D,\ M\asymp_q B^3\) we obtain,
for \(h\ge4\),
\[
 \log B^*\le10\log B+O(1),\quad
 \log Q^*\le4\log B-h\log p+O(1),\quad
 \log\Pi^*\ge36\log B+h\log p-O(1).
\]
Here \(B^*\ll BM^3\), \(Q^*\) divides \(|D|/p^h\), and \(p\) alone contributes at least \(6\log T+(h-3)\log p\) to \(\log\Pi^*\). We use \(M^2/p<T\le M^2\).
At \(\kappa=(5\alpha+2\beta)/18\) the coefficient
\(10\alpha+4\beta-36\kappa\) vanishes. Thus
\[
 \alpha\log B^*+\beta\log Q^*-\kappa\log\Pi^*
          \le-(\beta+\kappa)h\log p+O(1)\longrightarrow-\infty ,
\]
contradicting \(M^*=1\). Larger \(\kappa\) also fail.
As in Section~\ref{s:integers}, the substitution
\((Y,X-hY)\) yields unbounded points at a cost of \(O(\log h)\).
This proves Theorem~\ref{c:restricted}.

\lead{Prescribing growing powers}
The two growth rates can also occur at matching unbounded values
\(m=q^{10j}\) for any fixed \(q\ge2\) and \(j\ge1\). For the larger exponent put
\(t=q^{2j}\) and take \((s,r)=(-\sigma,2)\) for odd \(q\),
\((-8\sigma,8)\) for even \(q\). Use \(F_{t,s}\) of \eqref{eq:family} and
\(P=(t(t^2+s),s-t^2)/r\).
A common odd prime factor of the numerators would divide \(s\), a signed power of \(2\).
For odd \(t\), one numerator has order \(1\) at \(2\) since \(t^2\equiv1\bmod8\).
For \(4\mid t\), \(v_2(s-t^2)=3\) and \(v_2(t(t^2+s))\ge5\). Thus the gcd is \(r\), and
\[
 F(x,y)=8s^2t^5/r^3=q^{10j},\qquad D=4s(s^2-11st^2-t^4).
\]
A rational root \(w\) is integral and satisfies \(t(w^2+s)=-w(w^2-s)\).
Hence \(w^2+s\ne0\) and \(w^2+s\mid2sw\), so \(w^2-8\le16|w|\).
Then \(|w|\le16\) and \(t\le16(16^2+8)=4\,224\). For larger \(t\) the cubic
is irreducible. For these \(t\), \(s>0\) gives \(D<0\). For \(s=-1\) we have
\((t^2-6)^2<D/4=t^4-11t^2-1<(t^2-5)^2\). For \(s=-8\),
\(D=32(t^4-88t^2-64)>0\) and \(v_2(D)=11\).

Thus the group is \(S_3\) in both signatures, with \(B=|s|t\) and \(M\asymp t^3\).

For the exponent \(1\) we use \(G_t\) of \eqref{eq:fixed}.
A rational root \(w\) would be integral and satisfy
\(t(3w^2-\sigma)=w(3\sigma-w^2)\). Since \(\gcd(3w^2-\sigma,w)=1\), we obtain \(3w^2-\sigma\mid8\sigma\),
so \(w=0,\pm1\) and \(|t|\le1\). Since \(G_t(-3t,1)=8\sigma t\), take
\[
 (t,F,P)=
 \begin{cases}
 (m/8,G_t,\sigma(-3t,1)) & (2\mid q),\\
 (m,G_t(4X+Y,Y)/8,\sigma(-(3t+1)/4,1)) & (2\nmid q).
 \end{cases}
\]
In the odd case \(t\equiv1\bmod4\), giving integral coefficients
\(8,6(t+1),3(1+2t-\sigma)/2,(1+3t-3\sigma-\sigma t)/8\).
The third or fourth is odd and the discriminant multiplier is \(4^6/8^4=1\).
In both cases \(D=3\sigma[6(t^2+\sigma)]^2,\ Q=1,\ M\asymp B\).
\newpage
\section{A refinement using the three roots}\label{s:saving}

Let \(L\) be the splitting field of \(F\) over \(K\). We send the three roots to \(0,1,\infty\) by a projective transformation and denote the image of \(P\) by \(\xi\). Our aim is to halve part of the bound by applying \(abc\) to \(\xi^2\). Squaring doubles the height. When \(\xi\ne-1\), the only new primes counted by \(N_L\) are those where \(\xi\) reduces to \(-1\) in odd characteristic.
Each ordering of the roots gives a choice of \(\xi\). For \(z\in L\setminus\{0,1,-1\}\) put
\[
 E(z)=\sum_{\substack{w\nmid2\\z\equiv-1\bmod w}}
       \frac{\log\Nm w}{[L:\Q]},\qquad
 E_*=\min\{E(\xi),E(1-\xi),E(\xi/(\xi-1))\}.
\]
We set \(E(-1)=0\) and handle this point directly. The other three orderings give reciprocals, so \(E_*\) is
independent of the ordering. Write \(B_K=\delta_K+N\).

\begin{prop}\label{p:saving}
For \(0<\eta<1,\ 0\le\kappa<1/3\) take \(\theta=\min(\eta/2,1-3\kappa)\).
With \(C^+=A(6d_0,\theta)+8\) we have
\begin{equation}\label{eq:better}
 (1-\eta)h(P)\le h(F)-\kappa R+
 \min\{B_K+\tfrac12 S_1,\ \tfrac12(B_K+E_*)\}+C^+ .
\end{equation}
Equivalently, we can subtract \(\tfrac12[B_K+S_1-E_*]_+\) from the main terms in \eqref{eq:main} if we use \(C^+\) in place of \(C\). The coefficient \(1/2\) of this saving is optimal.
\end{prop}
\begin{proof}[Proof of the bound]
We have \([L:\Q]\le6d_0\) since the Galois group over \(K\) acts faithfully on three roots. Write \(F=cL_1L_2L_3\) over \(L\) with linear \(L_i\), and let
\([i,j]\) be the determinant of their coefficient rows. For cyclic \((i,j,k)\) put
\[
 A_i=c[j,k]L_i(P),\qquad H=h(A_1:A_2:A_3),\qquad \xi=-A_1/A_2.
\]
These are the root differences in \cite[(2.4)]{Le} up to a common scalar
and orientation. Indeed, in a coordinate with pole at \(P\) the difference
of roots \(j,k\) is proportional to \([j,k]/(L_j(P)L_k(P))\).
We have \(\sum A_i=0,\ (A_1A_2A_3)^2=DF(P)^2\), and each pair of rows
of the map \(P\mapsto(A_i)_i\) has determinant with square \(D\).
Indeed, the determinant is \(\pm c^2[1,2][2,3][3,1]\).
This choice of \(\xi\) sends the roots of \(L_1,L_2,L_3\) to \(0,\infty,1\),
respectively. In particular \(H=h(\xi:1:1-\xi)\).

Extend the valuation of \(v\) to \(L\) with the same scale on \(K\),
writing \(\vt\) for this extension. In primitive local coordinates let
\[
 b_v=\min_i\vt(A_i),\qquad J'_v=e_v/2-b_v,\qquad J'=\sum_v J'_v\omega_v ,
\]
summing over finite places. The minimum is independent of the extension
since Galois acts by signed permutations. Take primitive local factors.
By Gauss's lemma \(c\) is a unit, so \(b_v\ge0\). Applying the
adjugate of two rows to the corresponding entries of \(A\) gives
a determinant of order \(e_v/2\) times the primitive column \(P\).
Hence \(b_v\le e_v/2\).

At infinity we normalize each \(L_i\) to have maximum norm \(1\). The Mahler
measure of \(F(X,1)\) equals \(|c|\), including for a factor \(Y\).
Indeed, each normalized factor has logarithmic mean zero on the
unit circle by Jensen's formula. The geometric mean is bounded by the
root mean square, so Parseval gives \(|c|\le2\|F\|\).
Thus each matrix entry has modulus at most \(4\|F\|\), and
\(\sqrt{|D|}\|P\|\le8\|F\|\max_i|A_i|\). The scale-invariant ratio
\(\|A\|\|F\|/(\|P\|\sqrt{|D|})\) contributes \(J'_v\omega_v\) over \(v\)
to the normalized log sum. By the product formula and \eqref{eq:D},
\begin{equation}\label{eq:two}
 h(P)\le h(F)+H-J'+\log8,\qquad
 0\le J'\le 2h(F)+\tfrac12\log54 .
\end{equation}
\newpage
\lead{Counting primes in the splitting field}
We put \(Z=\delta_L+N_L(\xi)\) and compare it with \(B_K=\delta_K+N\). We claim
\begin{equation}\label{eq:descent}
 Z\le B_K+S_1/2+J'-R/3+2\log6,\qquad J'\ge S_1/2+R/3.
\end{equation}
If the ramification index and different exponent above \(v\) are \(r,d\),
the contribution to \(Z-\delta_K\) in units of \(\omega_v\) is
\((d+I)/r\), where \(I\) indicates that the three orders of the \(A_i\)
are not all equal. This follows from the relative discriminant formula, since the test for \(I\) is Galois invariant and
\(\sum_{w\mid v}\log\Nm w/[L:\Q]=\omega_v/r\).
For \(v\mid6\) use \(d\le r-1+rv(r)\) \cite[Ch.~III, Prop.~13 and Remark~1]{Serre}
and \(r\mid6\) to bound the contribution by \(1+v(6)\le2v(6)\).
Away from \(6\), tame inertia is cyclic in \(S_3\), so \(r\le3\),
\(d=r-1\) and the contribution is at most one. This suffices for \(f_v>0\).

Suppose \(v\nmid6\) and \(f_v=0\). The orders of the \(A_i\) are those
of the three determinants and sum to \(e_v/2\). Thus \(b_v\le e_v/6\).
\begin{center}
\begin{tabular}{@{}lp{.825\linewidth}@{}}
\toprule
Order & Local estimate\\
\midrule
\(e_v=0\) & Distinct reduced roots force trivial inertia. All orders vanish.\\[3pt]
\(e_v=1\) & Since \(b_v\in r^{-1}\Z\), one has \(b_v=0\). Thus \(J'_v=1/2\) and the other \(1/2\) comes from \(S_1/2\).\\[3pt]
\(e_v=2\) & Either \(b_v=0\) and \(J'_v=1\), or \(r=3\) and all three orders are \(1/3\). Then \(I=0\) and \(d/r=2/3=J'_v\).\\[3pt]
\(e_v\ge3\) & We have \(J'_v\ge e_v/3=1+R_v/3\).\\
\bottomrule
\end{tabular}
\end{center}
To see the second case at \(e_v=2\), note that \(0<b_v\le1/3\) and \(b_v\in r^{-1}\Z\)
force \(r=3,\ b_v=1/3\), exhausting the sum of the three orders.
Summing proves \eqref{eq:descent}. For example, \(F=X^3-pY^3,\ P=(1:0)\),
\(p>3\) prime, realizes the second case at \(e_p=2\). Counting \(p\) with full weight over \(\Q\) would add \((\log p)/3\) to the estimate.

\lead{Comparing the two applications of \(abc\)}
For any transform \(z\) in the minimum, \(H=h(z:1:1-z)\le h(z)+\log2\).
If a transform is \(-1\), then \(H=\log2\) and the bound below is immediate. Otherwise
\(N_L(z^2)=N_L(\xi)+E(z)\), since the only new primes come from \(1+z\)
at odd places. Applying \eqref{eq:abc} to \(\xi\) and to \(z^2\) for a minimizing transform \(z\), both of degree at most \(6d_0\), gives
\[
 (1-\theta)H\le\min\{Z,(Z+E_*)/2\}+A(6d_0,\theta)+\log2 .
\]
For the second entry in the minimum we use \(J'\ge S_1/2+R/3\). Thus \eqref{eq:descent} bounds the minimum by
\[
 J'-R/3+2\log6+\min\{B_K+S_1/2,(B_K+E_*)/2\}.
\]
We multiply \eqref{eq:two} by \(1-\theta\) and insert this estimate.
After cancellation the residual term is \(\theta J'\). Bound it by
\(\theta(2h(F)+\tfrac12\log54)\), and use the same split at \(h(P)=h(F)-\kappa R\) as in Section~\ref{s:proof}. The constant follows from
\(\log8+\log2+2\log6+\tfrac14\log54<8\). This proves \eqref{eq:better}.
\end{proof}

\lead{The two corrections together}
In \eqref{eq:region}, subtract \(\tfrac12[B_K+S_1-E_*]_+\) from the right side.
Make the same subtraction in the logarithmic bound of Theorem~\ref{c:restricted}.
All coefficient conditions of Theorems~\ref{t:main}, \ref{t:end}, \ref{c:restricted}
and Corollary~\ref{c:five} remain exact. Sufficiency follows by applying Section~\ref{s:integers}
to \eqref{eq:better}. In the scaled estimates of Sections~\ref{s:integers} and~\ref{s:families} the saving is multiplied by a number at least one, so the same subtraction remains valid. Necessity follows by dropping the nonnegative saving.
For numerical use, take the smaller full right side of \eqref{eq:main}
and \eqref{eq:better}, including their constants.
\newpage
\section{Applications on the three-point line}\label{s:abcapp}

\lead{A family attaining the optimal saving}
We first prove optimality in Proposition~\ref{p:saving}. Over \(\Q\), take \(F=XY(X-Y)\), \(t=3^j\) with \(j\ge1\), and \(\xi=(t-1)/(t+1)\). Put \(P=(\xi:1)\). Its primitive coordinates differ by \(1\) and sum to \(t\). Hence
\(E_*\le\log3\) and \(N\le2h(\xi)\). Equation~\eqref{eq:better} gives
\(N\ge 2(1-\eta)h(\xi)-O_\eta(1)\), so \(N/h(\xi)\to2\).
Indeed we first let \(j\to\infty\) and then \(\eta\downarrow0\). Replacing \(1/2\) by \(c>1/2\) would force \(1-\eta\le2(1-c)\) for every \(\eta\), a contradiction.

\lead{Both savings on the same sequence}
We keep the same \(\xi\). For odd \(j\ge3\) put \(a=(t-1)/2,\ b=(t+1)/2\). Complete \((a,b)^t\)
to a matrix \(U\) of determinant the largest power \(T\) of \(5\) at most
\(b^2\), with entries \(O(b)\) as in Section~\ref{s:families}. Set
\(G(X,Y)=F(U(Y,X-jY)^t)\) and \(P_j=(j,1)\).
For odd \(j\), \(3^j\equiv\pm2\bmod5\), so \(5\nmid ab\) and \(G\) is primitive. Its discriminant is \(T^6\),
its value is \(-ab\), and the cross-ratio is unchanged up to ordering.
Consequently \(S_1=0,\ R=12\log t+O(1)\), and
\[
 h(G)=3\log t+O(\log j),\qquad N=(2+o(1))\log t,\qquad E_*\le\log3 .
\]
The lower bound for \(h(G)\) follows from \eqref{eq:D} using \(\mathcal D=\log(T^6)\).
Dividing the right side of \eqref{eq:better} by \(\log t\) now gives the
limit \(4-12\kappa\), compared with \(5\) in \eqref{eq:main} at \(\kappa=0\).

\lead{Quadratic fields}
For a root of \(\xi^2-2^j\xi-1=0\), \(j\ge2\), take \(K=\Q(\xi)\)
and \(F=XY(X-Y),\ P=(\xi:1)\). The element \(\xi\) is a unit and the norms of \(1+\xi,1-\xi\)
are \(2^j,-2^j\), respectively. Thus \(N\le\log2\), \(E_*=0\).
Since \(h(\xi)=j\log2/2+O(1)\) and \(\delta_K\le 2h(\xi)+O(1)\),
\eqref{eq:better} gives \(\delta_K/h(\xi)\to2\). On the other hand, \(\xi^2\) is the norm-one example of Section~\ref{s:sharp}. Its height is twice that of \(\xi\) and its prime count is still bounded. Thus we cannot halve the coefficient of \(\delta_K\) uniformly.

\lead{Three ways to square an integer sum}
Let \(a+b=c\) with coprime positive integers \(a\ne b\). Put \(R_0=\rad(abc)\),
\(g=\gcd(4ab,(a-b)^2)\), and \(\rad_{\rm odd}(u)=\prod_{p\mid u,\,p>2}p\).
For an integer \(n\ge0\) set
\[
 \gamma=1+1/(n+1),\qquad K_n=T_3(12n+90).
\]
Define
\[
 L_\gamma=\min\{\sqrt g\,\rad_{\rm odd}(|a-b|)^{\gamma/2},
              \rad_{\rm odd}(a+2b)^{\gamma/2},\rad_{\rm odd}(2a+b)^{\gamma/2}\}.
\]
Then
\begin{equation}\label{eq:three}
 c\le\min\{K_n R_0^\gamma,\ \sqrt{K_n}\,R_0^{\gamma/2}L_\gamma\}.
\end{equation}
The square constructions are classical \cite[\S2.4]{MM}. To keep track of
the factor at \(2\), we apply integer \(abc\) \cite[project 11]{AAC} to the original triple
and to the three decompositions
\[
 c^2=4ab+(a-b)^2=a(a+2b)+b^2=b(2a+b)+a^2 .
\]
The first gcd is \(1\) for odd \(c\) and \(4\) for even \(c\).
Divide that triple by \(g\), leaving largest entry \(c^2/g\). The other
two triples are already primitive. For \(d=|a-b|,a+2b,2a+b\), respectively,
the radical of the corresponding primitive triple is exactly
\[
 R_0\,\rad_{\rm odd}(d).
\]
Indeed, \(\gcd(d,abc)\) has no odd prime divisor, and division by \(g\)
changes no odd prime in the product. Every primitive triple has an even
entry, so the factor \(2\) occurs once in each radical. Taking square roots
gives \eqref{eq:three}. In particular, if \(J_0=\min_d\rad(d)\) over these three
values of \(d\), then \(L_\gamma\le 2^{1-\gamma/2}J_0^{\gamma/2}\), since \(g=4\)
requires \(a-b\) even.

For \(c=3^j,\ a=(c-1)/2,\ b=a+1\), we have \(L_\gamma=1\).
Equation~\eqref{eq:three} yields \(R_0\ge(c^2/K_n)^{1/\gamma}\), whereas \(R_0\le3ab\).
Letting \(j\to\infty\) before \(n\to\infty\) gives \(\log R_0/\log c\to2\).
\newpage
\section{Applications to Thue--Mahler equations}\label{s:apps}

We return to primitive integral forms and primitive integer pairs as in Section~\ref{s:integers}. If \(Q\le B^a,\ \Pi\ge B^b\)
for real \(a,b\ge0\), then \eqref{eq:int} gives
\[
 M^{1-\eta}\ll_{\eta,\kappa} B^{1+a/2-\kappa b}\rad(|m|).
\]
Conversely, along a sequence with \(B\to\infty\) and \(\rad(|m|)=B^{o(1)}\),
\(M\ge B^{1+\rho}\) for fixed \(\rho>0\) forces
\(\liminf\log Q/\log B\ge2\rho\) at \(\kappa=0\).
The conclusion \(Q=B^{4+o(1)}\) in \eqref{eq:near} still allows repeated prime factors in \(D\). For example, in
\eqref{eq:family} with \(s=1,\ t=3^{2j},\ r=2\) as in Section~\ref{s:families}, one has \(4\mid D\).

\begin{thm}\label{t:max}
Fix an integer \(q\ge2\) and a row of the table. Let \(F\) range over the irreducible forms in that row with \(B\le H\). Write \(\cM_q(H)\) for the largest \(M\) among their primitive solutions of \(F(x,y)=q^n\) with \(n\ge1\). Set \(\cM_q(H)=1\) if there is no such solution.
Then \(\cM_q(H)=H^{b_0+o(1)}\) as \(H\to\infty\).
The same conclusion holds if the value is fixed at \(q^3\), now including \(q=1\).
\end{thm}
\begin{center}
\begin{tabular}{@{}lclc@{}}
\toprule
Galois group & Real roots & Further restriction & \(b_0\)\\
\midrule
\(C_3\) & \(3\) & None & \(1\)\\
\(S_3\) & \(1\) or \(3\) & \(D=3\sigma u^2,\ u\in\Z,\ \sigma=\operatorname{sgn}D\) & \(1\)\\
\(S_3\) & \(1\) or \(3\) & None & \(3\)\\
\bottomrule
\end{tabular}
\end{center}
\noindent
The two \(S_3\) rows hold for each signature separately.
The exponent in the second row is still \(1\) if we replace
\(D=3\sigma u^2\) by the weaker restriction \(Q=1\).

\begin{proof}
For \(C_3\) the discriminant is a square by the sign character. Thus \(Q=1\)
in the first two rows. For the last row use \(Q\le54B^4\).
Since \(\rad(q^n)=\rad(q)\), \eqref{eq:int} at \(\kappa=0\) gives
\(\cM_q(H)^{1-\eta}\ll_{q,\eta}H^{b_0}\). It suffices to give lower bounds at the fixed cube.

For the last row, Section~\ref{s:families} gives \(B\asymp_q\fn^{n/2}\)
and \(M\asymp_q B^3\). Taking the last term with \(C_q\fn^{n/2}\le H\)
for a uniform upper factor \(C_q\) gives \(M\gg_q H^3\), since \(n\)
increases by \(96\).

For the first two rows, we need to control the gaps between consecutive denominators in Section~\ref{s:families}. We apply \eqref{eq:int} with \(\kappa=0\) to the fixed form \(F_0\) at
\((p_i,d_i)\). Since \(Q=1\) for every nonzero value, factoring at
\(\zeta\) gives
\[
 d_i^{1-\eta}\ll_{\eta,F_0}\rad(|F_0(p_i,d_i)|)
 \le |F_0(p_i,d_i)|\ll_{F_0}d_i^2/d_{i+1}.
\]
Thus \(d_{i+1}\ll_{\eta,F_0} d_i^{1+\eta}\).
Choose the last \(i\) with \(C_qd_i\le H\), using the upper bound
\(B_i'\le C_qd_i\) after the lift. Then
\(M_i'\gg_q d_i\gg_{q,\eta}H^{1/(1+\eta)}\).
Let \(\eta\downarrow0\) to conclude.
\end{proof}

\lead{A fixed finite set of primes}
All exponents remain valid if the prime factors of \(|m|\) must lie
in a fixed finite set \(S\), even \(S=\varnothing\). Use
\(\rad(|m|)\le\prod_{p\in S}p\) and the lower bounds at \(m=1\).

\lead{Growing powers for the cyclic row}
Let \(q\ge2\) and \(j\ge1\). For odd \(q\) put \(u=1\), and for even \(q\) put \(u=2\). Set
\(t=(q^{5j}/u^3-u)/2,\ v=t-u\) and
\[
 F=uX^3-vX^2Y-(v+3u)XY^2-uY^3 .
\]
For \(u=1\) these are the simplest cubics of \cite{LW}. For \(u=2\),
\(t=q^{5j}/16-1\) is odd. Hence \(\gcd(t,u)=1\) and both vectors are
primitive. We have \(F(-t,-u)=q^{5j},\ D=(v^2+3uv+9u^2)^2\)
and \(M=t,\ B=t+2u\) for large \(j\). By the rational root test, a root \(w\in\Q\) has numerator and denominator dividing \(u\), so there are only finitely many candidates. Neither \(0\) nor \(-1\) is a root, so the nonzero
coefficient \(-w(w+1)\) of \(v\) excludes every candidate \(w\) for large \(j\).
\newpage
\lead{Perfect powers with variable base}
We now fix an integer exponent \(k\ge4\) and let the integer base \(z\ge2\) vary. For each row of Theorem~\ref{t:max}, let \(\cM^{(k)}(H)\) be the corresponding maximum with \(m=z^k\). Then
\begin{equation}\label{eq:powers}
 b_0\le e(k):=\limsup_{H\to\infty}\frac{\log\cM^{(k)}(H)}{\log H}
 \le\frac{kb_0+1}{k-3},\qquad \lim_{k\to\infty}e(k)=b_0 .
\end{equation}
For the lower bound we take \(q=2^k\) in the fixed-cube case, so \(q^3=8^k\). For the upper bound,
\(\rad(z)\le z\le(4BM^3)^{1/k}\) gives \(M^{1-\eta-3/k}\ll_\eta B^{b_0+1/k}\).
With \(u=1-3/k\ge1/4\) and \(0<\eta\le\min(1/8,\eps/104)\), the increase
in the exponent is \((b_0+1/k)\eta/[u(u-\eta)]\le104\eta\).
Thus \(M\ll_\eps B^{(kb_0+1)/(k-3)+\eps}\) uniformly for \(k\ge4\).
This gives the limiting exponent. The exact value for fixed \(k\) remains
undetermined here. For \(k=3\) the exponent \(1-\eta-3/k\) is negative.

\lead{Three examples with positive discriminant}

Each row gives a primitive solution. Irreducibility follows from the
rational root test. The first and third forms both have \(Q=1\), although
only the first has square discriminant.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
\(F(X,Y)\) & \((x,y)\) & \(m\) & \(D\) & \(Q\)\\
\midrule
\(X^3-12X^2Y-15XY^2-Y^3\) & \((-13,-1)\) & \(3^3\) & \(189^2\) & \(1\)\\
\(X^3+9X^2Y+XY^2-9Y^3\) & \((360,-41)\) & \(3^{10}\) & \(22\,676\) & \(5\,669\)\\
\(8X^3+60X^2Y+27XY^2+2Y^3\) & \((-7,1)\) & \(3^2\) & \(726\,192\) & \(1\)\\
\bottomrule
\end{tabular}
\end{center}

\lead{The Tate normal form in the second example}
In \eqref{eq:family} assume \(stD\ne0\) and put \(b=-t^2/s\).
For the Tate normal form \(y^2+(1-b)xy-by=x^3-bx^2\) of \cite[p.~25]{AA},
\[
 c_4=b^4-12b^3+14b^2+12b+1,\qquad \Delta=b^5(b^2-11b-1).
\]
At the point in \eqref{eq:family}, substitution gives \(U/W=c_4^3/(1728\Delta)\).
The second row uses \(t=9,\ s=-1\) and divides both coordinates by \(2\).

\section{Comparison with other inequalities}\label{s:prior}

\subsection{Height bounds over number fields}

To compare the estimates we write \(H_\eta=(1-\eta)h(P)\) and
\(B_K=\delta_K+N\). The first four rows of the table concern a varying
binary cubic. The last two specialize to \(F=XY(X-Y)\) and \(P=(z:1)\).
All degrees of number fields are bounded by \(d_0\).
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}ll@{}}
\toprule
Source & Upper bound for \(H_\eta\)\\
\midrule
OpenAI, Theorem B \cite{OAI}, degree \(3\) & \(N+O_{d_0,\eta}(1+h(F)+\delta_K)\)\\
Goel \cite[Theorem 6(3)]{Goel2}, degree \(3\) & \(B_K+O_{d_0,\eta}(1+h(F))\)\\
Theorem~\ref{t:main}, \(\kappa=\beta=0\) & \(B_K+3h(F)+C+\tfrac12\log54\)\\
Theorem~\ref{t:main}, \(\beta=1/2\) & \(B_K+h(F)+\tfrac12 S_1-\kappa R+C\)\\
\midrule
Mochizuki, IUT IV, Cor.~2.3 \cite{IUT4} & \(B_K+O_{d_0,\eta}(1)\)\\
Proposition~\ref{p:saving}, fixed three points & \(\min\{B_K,(B_K+E_*)/2\}+C^+\)\\
\bottomrule
\end{tabular}
\end{center}

\lead{Varying forms}
OpenAI's Theorem B uses the same local normalization for all degrees at least \(3\). Theorem C treats marked curves. Both leave the error constants unspecified. In Goel \cite[Theorem 6(3)]{Goel2} we take the base field \(\Q\), the extension \(K\) and the set of primes counted by \(N\).
The relative discriminant term then equals \(\delta_K\).
In \cite[(6.2)]{Goel}, taking \(d_1=3,\ c_1=0,\ c_\infty=1\)
in the pointwise statement gives the coefficient \(3+\eps\) on \(h(F)\)
outside a proper closed set for finite points. Theorem~\ref{t:main} applies to every \(P\) with \(F(P)\ne0\) and separates \(S_1\) and \(R\).
\newpage
\lead{The three marked points and Le's method}
In Section~\ref{s:saving} we can replace \eqref{eq:abc} by OpenAI's
three-point bound \cite[Corollary 1.1]{Vojta} with degree bound \(6d_0\)
and rational \(0<\eps\le\theta/(1-\theta)\). The constant is computable. In Le's inequality \cite[(2.3)]{Le} we may take the splitting field
\(L\) as both fields, pole \(\infty\), coordinate \(T\), and
\(T(T-1)(T-\xi)\). Outside the primes counted by \(N_L(\xi)\) the
four sections of the standard line are disjoint. The difference height
divided by \([L:\Q]\) is \(H\). Choose \(s\ge6d_0\) with
\(1/(s+1)\le\theta/(1-\theta)\). For \(z^2\ne1\) we repeat this with \(z^2\) in place of \(\xi\).
With the local estimates in \eqref{eq:descent}, this gives \eqref{eq:better} with a different constant. To prove necessity at the endpoints, we use the families in Sections~\ref{s:integers} and~\ref{s:families}.

\lead{Fixed marked points}
For a fixed hyperbolic pair \((C,D_0)\), Corollary~2.3 of
\emph{Inter-universal Teichmüller Theory} (IUT) IV \cite{IUT4} gives
\[
 h_{K_C+D_0}\le(1+\eps)(\text{log-different}+\text{log-conductor})+O(1)
\]
on points of bounded degree. On the three-point line we set
\(\eta=\eps/(1+\eps)\). Applying this bound to the point and, except at \(-1\), to the square
of a minimizing transform also gives the last row up to an additive constant.
Indeed, for \(z\in E\subseteq L\), one has
\(\delta_E+N_E(z)\le\delta_L+N_L(z)\).
Above a counted place \(v\), each \(w\) contributes one count and a different
exponent at least \(e(w/v)-1\) \cite[Ch.~III]{Serre}. Summing proves the claim
even when squaring reduces the field of definition. In the fixed case the second bound improves
the main term precisely when \(E_*<B_K\).

\subsection{Explicit bounds for integers}

Let \(a,b\) be coprime positive integers with \(a+b=c\).
Set \(\eps=1/41\) and \(R_0=\rad(abc)\).
\begin{center}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}ll@{}}
\toprule
Source & Upper bound for \(c\)\\
\midrule
OpenAI \cite[Theorem A]{OAI} & \(\max\{T_6(4.2\times10^{16}),R_0^{42/41}\}\)\\
Mochizuki et al.\ \cite[Theorem A(ii)]{Explicit} &
 \(2^{5/2}\max\{\exp(8.5\times10^{29}\cdot41^{166/81}),R_0^{63/41}\}\)\\
Alpöge et al.\ \cite[project 11]{AAC}, \(n=40\) & \(T_3(570)R_0^{42/41}\)\\
Equation~\eqref{eq:three}, \(n=40,\ a\ne b\) & \(\min\{K_{40}R_0^{42/41},\sqrt{K_{40}}R_0^{21/41}L_{42/41}\}\)\\
\bottomrule
\end{tabular}
\end{center}
The first row gives a threshold and the third a multiplier. To compare thresholds, we take \(n=41\) in \cite{AAC}. If \(c\ge R_0^{42/41}\), then
\(c\le T_3(582)c^{1763/1764}\), so \(c\le T_3(582)^{1764}<T_3(583)\).
The second row has a smaller constant term and a larger radical exponent.

\subsection{Thue and Thue--Mahler bounds}
Over \(\Q\) with \(m\ne0\) fixed, Le \cite[Theorem 1.4(b)]{Le} obtains
\(M\ll_{m,\eps} B|D|^{1/2+\eps/4}\ll_{m,\eps}B^{3+\eps}\) in degree \(3\).
Le's introduction also notes a Hall-type obstruction with solution size \(\gg B^3\). By \eqref{eq:int} with \(\kappa=0\),
\[
 M\ll_\eps B^{1+\eps}\rad(|m|)^{1+\eps}\sqrt Q .
\]
Indeed, raise \eqref{eq:int} to \(1/(1-\eta)=1+\eps/3\) and use \(Q\le54B^4\)
on \(Q^{\eps/6}\). The constant is independent of \(m\). Theorem~\ref{c:restricted} treats both \(S_3\) signatures at every fixed cube.

If all prime divisors of \(m\) lie in a finite set \(S\), we apply Høystad \cite{Hoy} to \(F(X,1)\), primitive and separable of degree \(2\) or \(3\). With homogeneous degree \(3\) this gives
\[
 (1-\eta)\log M < \sum_{p\in S}\log p+
 3R_{\rm H}(3,\lceil1/\eta\rceil)\bigl(1+\log(|a|+|b|+|c|+|d|)\bigr).
\]
We take the auxiliary integer \(1\) and write \(R_{\rm H}\) for Høystad's multiplier. Section~\ref{s:apps} gives the two optimal exponents of \(B\) for fixed \(S\).
Chudnovsky \cite[Lemma 4.1]{Ch} uses \eqref{eq:cayley} and integer \(abc\)
to bound the Hessian when \(F(x,y)=1\) and \(D>0\). The local estimate
\eqref{eq:loc} treats a varying value and both signs of \(D\).
\newpage
\lead{Verification and data}
We checked the identities symbolically and tested \(9\,748\) instances of the families with growing powers, \(199\) instances with \(m=1\), and \(20\,497\) changes of variables from \(1\) to \(q^3\).
We enumerated all \(15\,384\) primitive inputs with \(B\le2\), \(M\le3\), and \(Dm\ne0\).
For the \(14\,864\) inputs with \(UV\ne0\), we verified \eqref{eq:loc} at each relevant prime.
We also checked \(768\) prime-power congruences, \(42\) integer constructions covering both signatures, and \(101\) odd exponents in the example combining both savings.

The proofs do not depend on these computations. The Lean checks in \cite{AAC} cover the two \(abc\) theorems we use. We have not formalized the proofs in this paper. The verification programs and their outputs are available from the author upon request.

\lead{Declaration on the use of artificial intelligence}
We directed the research and chose to study how the discriminant affects height bounds for binary cubic forms.
We used Codex (OpenAI, GPT-6) to review the literature, develop and check the mathematical arguments, and write and run the verification programs.
Under our direction, Codex drafted most of the English text and helped prepare the \LaTeX{} source.
We have personally checked and understood some parts of this work.
We take full responsibility for the mathematical arguments, the computational results, and the final text.

\begingroup
\fontsize{9.6}{11.3}\selectfont

\endgroup
\end{document}